\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Coarse embeddings of graphs of large girth into a superreflexive Banach space},
 pdfauthor={Samir Hamad},
 pdfsubject={Super-expanders, nonlinear spectral gaps and uniform curvature}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\title[Graphs of large girth and super-expanders]
{Coarse embeddings of graphs of large girth\\
into a superreflexive Banach space}

\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{15 December 2026}


\begin{document}

\begin{abstract}
We propose a proof that there is a separable uniformly convex
Banach space $X$ into which every sequence of finite connected
graphs of uniformly bounded degree and girth tending to infinity
admits a coarse embedding. In particular, no expander sequence
of girth tending to infinity is a super-expander. For a graph of
maximum degree at most $d$ and finite girth $g$, we obtain a lower
bound $c_d(\log g)^{1/5}$ for its quadratic Poincar\'e constant
with respect to $X$. We also show that the unit sphere of $X$
does not embed uniformly into any Hilbert space and that no
equivalent norm on $X$ is curved in the sense of Pisier.
\end{abstract}
\maketitle

\section{Introduction}

Let $G=(V,E)$ be a finite simple connected graph with at least two
vertices. We write $d_G$ for the shortest path metric and $g(G)$
for the girth, with $g(G)=\infty$ for a tree. For a Banach space
$Y$ let $\gamma_Y(G)$ be the least $\gamma$ such that
\begin{equation}\label{eq:poincare}
 \frac1{|V|^2}\sum_{u,v\in V}\|f(u)-f(v)\|^2
 \le \frac{\gamma}{|E|}\sum_{\{u,v\}\in E}\|f(u)-f(v)\|^2
\end{equation}
for every $f:V\to Y$. We count each edge once. A sequence of
$d$-regular graphs $G_n=(V_n,E_n)$, with $d$ fixed and
$|V_n|\to\infty$, is an expander sequence if
$\sup_n\gamma_{\R}(G_n)<\infty$. It is a super-expander if
$\sup_n\gamma_Y(G_n)<\infty$ for every superreflexive Banach space
$Y$. The bound may depend on $Y$. Recall that a Banach space is
superreflexive if every Banach space finitely representable in it
is reflexive.

Matou\v{s}ek's extrapolation argument \cite{mat} rules out coarse
embeddings of expanders into $\ell_p$ for $1\le p<\infty$.
Lafforgue \cite{laf,laf2} constructed the first super-expanders
using strong Banach property~$(T)$. Mendel and Naor
\cite{mn1,mn2} gave a construction using the zigzag product.
They asked whether every expander is a super-expander and whether
there are graphs of bounded degree and logarithmic girth which
do not admit a coarse embedding into any superreflexive Banach
space. See \cite[p.~5]{mn2} and, for the questions concerning
super-expanders of large girth, \cite[Questions~2.2 and~2.3]{dls}.

Recall that a sequence $(G_n)$ admits a coarse embedding into $Y$
if there are maps $F_n:V_n\to Y$ and nondecreasing functions
$\rho_-,\rho_+:[0,\infty)\to[0,\infty)$, with
$\lim_{t\to\infty}\rho_-(t)=\infty$, such that
\[
  \rho_-(d_{G_n}(u,v))\le\|F_n(u)-F_n(v)\|
                 \le\rho_+(d_{G_n}(u,v))
       \qquad(u,v\in V_n,\ n\ge1).
\]
On a coarse disjoint union we use a metric restricting to $d_{G_n}$
on each $V_n$ such that, for every $t<\infty$, only finitely many
pairs in distinct components are at distance at most $t$.
Chen, Wang and Yu \cite[Example~2.5]{cwy} used the universal
covering trees to obtain a fibred coarse embedding into Hilbert
space when $g(G_n)\to\infty$. We construct ordinary coarse
embeddings. The target space is independent of the degree bound
and of the rate at which the girth tends to infinity.

\pagebreak[2]
\begin{theorem}\label{thm:main}
There is a separable uniformly convex Banach space $X$ with the
following properties.
\begin{enumerate}
\item Every sequence of finite connected graphs of uniformly
bounded degree and girth tending to infinity admits a coarse
embedding into $X$. The same holds for its coarse disjoint union.
\item For every $d\ge3$ there is $c_d>0$ such that every finite
connected graph $G=(V,E)$ of maximum degree at most $d$ satisfies
\begin{equation}\label{eq:gamma}
 \gamma_X(G)\ge c_d\big(\log\min\{g(G),|V|\}\big)^{1/5}.
\end{equation}
\end{enumerate}
\end{theorem}

By \eqref{eq:gamma}, no expander sequence of girth tending to
infinity is a super-expander. Lubotzky, Phillips and Sarnak
\cite{lps} constructed expanders of logarithmic girth. Together
with the first part of Theorem~\ref{thm:main}, this gives negative
answers to both questions of Mendel and Naor.

The logarithmic girth expanders of Arzhantseva and Biswas on $\SL_m(\F_p)$
are not super-expanders, answering \cite[Question~6.4]{ab}.
For $m\ge3$, Oppenheim \cite[Theorem~1.6]{opp} proved that the
Cayley graphs of the same groups obtained by reducing a fixed
finite generating set of $\SL_m(\Z)$ modulo $p$ are super-expanders.
The generators in \cite{ab} generate a free subgroup of $\SL_m(\Z)$.

The same space $X$ also gives negative answers to two questions
about uniform homeomorphisms. Baudier \cite[Problem~3]{ba} asked
whether the unit sphere of every separable infinite-dimensional
superreflexive Banach space is uniformly homeomorphic to the unit
sphere of $\ell_2$. Kalton \cite[Problem~6.3]{ka} asked the
corresponding question for closed unit balls. By
Corollary~\ref{cor:sphere}, even the unit sphere of $X$ fails
to embed uniformly into any Hilbert space.

We shall use the following finite form of the construction.

\begin{proposition}\label{prop:finite}
There are absolute constants $b,C>0$ and $K<4$ with the following
property. For each integer $d\ge3$ there is $a_d>0$ such that,
if $R$ is a positive integer and $G=(V,E)$ has maximum degree
at most $d$ and $g(G)>\exp(a_dR^5)$, there is a norm $N$ on
$\C^V$ satisfying
\begin{equation}\label{eq:vnj}
 N(x+y)^2+N(x-y)^2\le K\big(N(x)^2+N(y)^2\big)
                       \qquad(x,y\in\C^V).
\end{equation}
There is a map $f:V\to(\C^V,N)$ such that
\begin{equation}\label{eq:scale}
 \begin{aligned}
 N(f(u)-f(v))&\le C/\sqrt R &&(\{u,v\}\in E),\\
 N(f(u)-f(v))&\ge b &&(d_G(u,v)\ge R).
 \end{aligned}
\end{equation}
\end{proposition}

The map in \eqref{eq:scale} has coordinates $F(d_G(v,w)/R)$
for a fixed rapidly decreasing function $F$. To define the norm
we join nearby points of a small set $S$ by geodesics. The
girth assumption makes their union a forest. We associate to it
a quadratic form $q_S$ and prove that $q_U|_{\C^S}\le A q_S$
for $S\subseteq U$ with $A<2$. The sets on which we test $x+y$
and $x-y$ in \eqref{eq:vnj} may differ. Passing to their union
allows us to use the parallelogram identity for a single form.

\section{A radial kernel on trees}

Put
\[
 \eta=\frac13,\qquad
 \Omega=\{z\in\C:\Re z\ge1,\ |\Im z|\le\eta\Re z\},\qquad
 F(t)=\exp\big(1-t-(1+t)^{5/4}\big)\quad(t\ge0).
\]
We have $F(0)=1$, $F(t)\le e^{-2t}$ and $F(t)\le e^{-t^{5/4}}$.
We need the last estimate to sum $F$ over spheres in a graph.
The restriction on $\Im z$ will be used when we change the root
of a tree.

\begin{lemma}\label{lem:measure}
There is a complex measure $\nu$ on $\Omega$ such that
\[
 F(t)=\int_\Omega e^{-tz}\,d\nu(z)\quad(t\ge0),\qquad
 \int_\Omega(1+|z|)\,d|\nu|(z)<\infty .
\]
\end{lemma}

\begin{proof}
Choose $\arctan 3<\varphi<2\pi/5$, which is possible since
$\tan(2\pi/5)=\sqrt{5+2\sqrt5}>3$. Put
$H(w)=\exp(1-w^{5/4})$, taking the principal branch. For
$|\arg w|\le\varphi$ we have
\[
        |H(w)|\le \exp\big(1-|w|^{5/4}\cos(5\varphi/4)\big).
\]
For $\sigma=\pm1$ write $b_\sigma=e^{i\sigma\varphi}$ and
$q_\sigma=1+i\sigma\eta$. The Cauchy integral formula on the
sector $\{w:\delta<|w|<M,\ |\arg w|<\varphi\}$ gives, on
letting $\delta\downarrow0$ and $M\to\infty$,
\[
 H(1+t)=\sum_{\sigma=\pm1}\frac{\sigma b_\sigma}{2\pi i}
             \int_0^\infty\frac{H(rb_\sigma)}{1+t-rb_\sigma}\,dr .
\]
Indeed, the two circular arcs give zero in the limit and the
upper ray is traversed towards the origin. Since
$\Re(q_\sigma b_\sigma)=\cos\varphi-\eta\sin\varphi<0$, we have
\[
 \frac1{1+t-rb_\sigma}
   =q_\sigma\int_0^\infty e^{-s q_\sigma(1+t-rb_\sigma)}\,ds .
\]
Multiplying the formula for $H(1+t)$ by $e^{-t}$, we obtain
the asserted representation by taking for $\nu$ the sum of
the images, under $(r,s)\mapsto1+s q_\sigma$, of the two measures
\[
 \frac{\sigma b_\sigma q_\sigma}{2\pi i}\,
 H(rb_\sigma)e^{-s q_\sigma(1-rb_\sigma)}\,dr\,ds
                 \qquad(r,s>0).
\]
The images lie in $\Omega$. The absolute values of the densities
multiplied by $1+|1+s q_\sigma|$ are bounded by a constant times
$(1+s)e^{-s}\exp(-r^{5/4}\cos(5\varphi/4))$. This proves the
moment estimate and justifies the changes in the order of integration.
\end{proof}

Fix $R\ge1$. For $z\in\Omega$ write $\lambda=e^{-z/R}$ and
$\rho=|\lambda|$. Then
\begin{equation}\label{eq:phase}
 \rho\le e^{-1/R},\qquad
 2|\Im\lambda|\le 2\eta\rho\log(1/\rho)\le\eta(1-\rho^2).
\end{equation}
The last inequality follows from $s\le\sinh s$ for $s=\log(1/\rho)$.

Let $T$ be a finite tree rooted at $o$. Attach an infinite ray at
$o$ and denote by $x=x_0,x_1,\ldots$ the path from $x$ to $o$
continued along this ray. On the enlarged vertex set put
\[
 h_x=(1-\rho^2)^{1/2}\sum_{j=0}^\infty\lambda^j e_{x_j},
 \qquad Q_{T,o,z}(a)=\norm{\sum_{x\in V(T)}a_x h_x}_2^2
                 \quad(a\in\C^{V(T)}),
\]
where the $e_y$ are the unit coordinate vectors. We use both
$\langle u,v\rangle=\sum_y u_y\overline{v_y}$ and
$[u,v]=\sum_y u_yv_y$.

The factorization of $\lambda^{d_T(x,y)}$ below is the rank one
case of the ray construction of Haagerup, Steenstrup and Szwarc
\cite[proof of Theorem~1.12]{hss}. Indeed, the Hankel matrix
associated with $n\mapsto\lambda^n$ has entries
$(1-\lambda^2)\lambda^{j+k}$. For the functions
$x\mapsto\lambda^{|x|}$ on a free group see also Pytlik and
Szwarc \cite{ps}.
We shall need to compare the forms for two choices of the ray.

\begin{lemma}\label{lem:tree}
For $x,y\in V(T)$ we have
\begin{equation}\label{eq:kernel}
 |\langle h_x,h_y\rangle|=\rho^{d_T(x,y)},\qquad
 [h_x,h_y]=\frac{1-\rho^2}{1-\lambda^2}\lambda^{d_T(x,y)} .
\end{equation}
For any two roots $o,o'$ and every $a\in\C^{V(T)}$,
\begin{equation}\label{eq:root}
 Q_{T,o',z}(a)\le A Q_{T,o,z}(a),\qquad
 A=\big(\sqrt{1+\eta^2}+\eta\big)^2
    =\frac{11+2\sqrt{10}}9<2 .
\end{equation}
\end{lemma}

\begin{proof}
If the paths from $x$ and $y$ first meet after $j$ and $k$
steps, respectively, then $j+k=d_T(x,y)$. Summing on the common
part of the paths gives
\[
 \langle h_x,h_y\rangle=\lambda^j\overline{\lambda}^{\,k},
 \qquad [h_x,h_y]=(1-\rho^2)\sum_{l\ge0}\lambda^{j+k+2l}.
\]
This proves \eqref{eq:kernel}.

Suppose $o\ne o'$. Attach a ray at each of $o,o'$. The two rays
and the path between the roots form a line which we identify
with $\Z$. Let $l(x)$ be the point of this line nearest to $x$
and put $r(x)=d(x,l(x))$. The paths for the two choices of root
agree up to $l(x)$. Thus the coordinates off the line in the two
sums defining the forms agree. On the line, apart from the common
factor $(1-\rho^2)^{1/2}$, the two sums have coordinates
\[
 u_n^+=\sum_{j\le n}\lambda^{n-j}b_j,\qquad
 u_n^-=\sum_{j\ge n}\lambda^{j-n}b_j,\qquad
 b_j=\sum_{l(x)=j}\lambda^{r(x)}a_x .
\]
In particular, the same sequence $b$ occurs in both convolutions.

Their Fourier multipliers are $(1-\lambda e^{\pm it})^{-1}$.
Put $D_\pm=|1-\lambda e^{\pm it}|$. We have
\begin{align*}
 |D_+^2-D_-^2|&=4|\Im\lambda|\,|\sin t|,\\
 D_+D_-&=|e^{-it}-2\Re\lambda+\rho^2 e^{it}|
                   \ge(1-\rho^2)|\sin t|.
\end{align*}
For $\sin t\ne0$, \eqref{eq:phase} gives
\[
 \left|\frac{D_+}{D_-}-\frac{D_-}{D_+}\right|\le 2\eta .
\]
For $\sin t=0$ the two denominators are equal. Hence both ratios
are at most $\sqrt{1+\eta^2}+\eta$. Parseval's identity now gives
\eqref{eq:root} on the line. Adding the same contribution off
the line to both squared norms proves the assertion.
\end{proof}

For a finite forest $W$ choose a root $o_T$ in each component $T$.
Let $d_W(x,y)=\infty$ on different components and put $F(\infty)=0$.
With $\nu$ as in Lemma~\ref{lem:measure}, write
\[
 Q_W(a)=\int_\Omega\sum_T Q_{T,o_T,z}(a|_{V(T)})\,d|\nu|(z),
 \qquad M_j=\int_\Omega |z|^j\,d|\nu|(z)\quad(j=0,1).
\]
This form is finite since $\|h_x\|_2=1$. We extend vectors on
subsets of $V(W)$ by zero.

\begin{lemma}\label{lem:forest}
For all $a,b\in\C^{V(W)}$ we have
\begin{equation}\label{eq:pairing}
 \left|\sum_{x,y\in V(W)}a_x b_y F(d_W(x,y)/R)\right|
           \le (1+\eta) Q_W(a)^{1/2} Q_W(b)^{1/2}.
\end{equation}
For every edge $\{u,v\}$ of $W$,
\begin{equation}\label{eq:edge}
                  Q_W(e_u-e_v)\le 2M_1/R .
\end{equation}
\end{lemma}

\begin{proof}
Use disjoint coordinate sets for different components and put
$H_z a=\sum_x a_x h_x$. By Lemma~\ref{lem:measure} and
\eqref{eq:kernel}, the sum in \eqref{eq:pairing} is
\[
 \int_\Omega\frac{1-\lambda^2}{1-\rho^2}
                      [H_z a,H_z b]\,d\nu(z).
\]
By \eqref{eq:phase},
\[
 \frac{|1-\lambda^2|}{1-\rho^2}
 \le 1+\frac{2\rho|\Im\lambda|}{1-\rho^2}\le1+\eta .
\]
Apply Cauchy--Schwarz first to the bilinear pairing and then to
the integral with respect to $|\nu|$. For adjacent $u,v$ the
Hermitian product $\langle h_u,h_v\rangle$ is either $\lambda$
or $\overline\lambda$. Consequently
\[
 Q_W(e_u-e_v)=2\int_\Omega(1-\Re\lambda)\,d|\nu|(z)
 \le 2\int_\Omega |z|/R\,d|\nu|(z)=2M_1/R ,
\]
where we used $|1-e^{-w}|\le |w|$ for $\Re w\ge0$.
\end{proof}

\section{From local quadratic forms to a norm}

The following lemma is independent of the graph. Fix
$A$ as in \eqref{eq:root} and choose once and for all
$A/2<\theta<1$.

\begin{lemma}\label{lem:norm}
Let $V$ be a nonempty finite set and $m=2^J$ for an integer $J\ge0$.
For every nonempty
$S\subseteq V$ of cardinality at most $m$ let $q_S$ be a positive
definite Hermitian form, written as a quadratic form on $\C^S$.
Assume that
\begin{equation}\label{eq:restriction}
 \|a\|_2^2\le q_S(a),\qquad q_U(a)\le A q_S(a)
   \quad(a\in\C^S,\ S\subseteq U,\ |U|\le m),
\end{equation}
where $a$ is extended by zero to $U$. Put
\[
 P_S(x)=\sup_{0\ne a\in\C^S}
    \frac{|\sum_{w\in S}a_w x_w|}{q_S(a)^{1/2}},\qquad
 p_j(x)=
 \begin{cases}
  \displaystyle\max_{1\le |S|\le 2^j}P_S(x),&0\le j\le J,\\
  \|x\|_2,&j>J .
 \end{cases}
\]
Then the norm
\begin{equation}\label{eq:norm}
 N(x)^2=(1-\theta)\sum_{j=0}^\infty\theta^j p_j(x)^2
                  \qquad(x\in\C^V)
\end{equation}
satisfies \eqref{eq:vnj} with $K=2A/\theta<4$.
\end{lemma}

\begin{proof}
Each $P_S$ is the norm of the linear functional
$a\mapsto\sum_{w\in S}a_w x_w$ on the Hilbert space with norm
$q_S^{1/2}$. Thus $P_S$ satisfies the parallelogram identity.
Also $P_S(x)\le\|x\|_2$, and the singleton sets separate points.
Hence each $p_j$ is a norm and \eqref{eq:norm} defines a norm.

For $j<J$ choose $S_+$ and $S_-$ on which the maxima defining
$p_j(x+y)$ and $p_j(x-y)$ are attained. Put $U=S_+\cup S_-$.
By testing $P_U$ on the zero extensions of vectors on $S_\pm$,
we obtain from \eqref{eq:restriction}
\[
               P_{S_\pm}(w)^2\le A P_U(w)^2 .
\]
Since $|U|\le2^{j+1}$, it follows that
\begin{align*}
 p_j(x+y)^2+p_j(x-y)^2
   &\le A\big(P_U(x+y)^2+P_U(x-y)^2\big)\\
   &=2A\big(P_U(x)^2+P_U(y)^2\big)\\
   &\le 2A\big(p_{j+1}(x)^2+p_{j+1}(y)^2\big).
\end{align*}
For $j\ge J$ the same inequality follows from $p_j\le\|\cdot\|_2$
and $p_{j+1}=\|\cdot\|_2$. Multiplying by $(1-\theta)\theta^j$
and summing gives
\[
 N(x+y)^2+N(x-y)^2
 \le\frac{2A}{\theta}(1-\theta)
       \sum_{j=1}^\infty\theta^j\big(p_j(x)^2+p_j(y)^2\big)
 \le\frac{2A}{\theta}\big(N(x)^2+N(y)^2\big).
 \qedhere
\]
\end{proof}

We now specify the forms. Let $R,d$ be as in
Proposition~\ref{prop:finite}. Given $m=2^J$ and a positive
integer $L$, suppose that
\begin{equation}\label{eq:cutoff}
 (m+2)(1+M_0)e^{-L/R}\le\frac1{2\sqrt R},
 \qquad g(G)>(m+2)^2 L .
\end{equation}
For $S\subseteq V$ with $1\le|S|\le m+2$ let $W_S$ consist of
the vertices of $S$ and all shortest paths between pairs of points
of $S$ at distance at most $L$. These paths are unique since
$g(G)>2L$. Their union has at most $\binom{m+2}{2}L$ edges,
so $W_S$ is a forest. We have $W_S\subseteq W_U$ for
$S\subseteq U$ and, for $x,y\in S$,
\begin{equation}\label{eq:distance}
 d_{W_S}(x,y)\ge d_G(x,y),\qquad
 d_{W_S}(x,y)=d_G(x,y)\quad\text{if }d_G(x,y)\le L.
\end{equation}
Choose a root in each component of each $W_S$ and put
\[
                 q_S(a)=\|a\|_2^2+Q_{W_S}(a)
                         \qquad(a\in\C^S).
\]

\begin{lemma}\label{lem:compare}
The forms $q_S$ satisfy \eqref{eq:restriction} even for
$|U|\le m+2$.
\end{lemma}

\begin{proof}
Only the upper estimate needs proof. Each component $T$ of $W_S$
is a subtree of a component $T'$ of $W_U$. Let $o$ be the vertex
of $T$ nearest to the root of $T'$. The paths from vertices of
$T$ to the root of $T'$ all pass through $o$ and agree thereafter.
Thus the Gram matrix on $T$ obtained using $T'$ is the one
obtained by rooting $T$ at $o$ and attaching a ray there.
By \eqref{eq:root}, the contribution to $Q_{W_U}(a)$ of pairs
in the same component of $W_S$ is at most $A Q_{W_S}(a)$.

If $x,y\in S$ lie in different components of $W_S$, then
$d_G(x,y)>L$. Even if $x$ and $y$ belong to the same component
of $W_U$, their Gram entry there has modulus at most $e^{-L/R}$
by \eqref{eq:kernel} and \eqref{eq:distance}. The total contribution
of these ordered pairs is bounded in absolute value by
\[
 M_0 e^{-L/R}\left(\sum_{x\in S}|a_x|\right)^2
   \le M_0 |S| e^{-L/R}\|a\|_2^2\le\tfrac12\|a\|_2^2 .
\]
Adding the Euclidean term gives
$q_U(a)\le\frac32\|a\|_2^2+A Q_{W_S}(a)\le A q_S(a)$.
\end{proof}

\section{Proof of Proposition~\ref{prop:finite}}

For the choice of $m$ we use the bound
\begin{equation}\label{eq:volume}
 B_R=\sum_{l=0}^\infty d^l F(l/R)^2\le \exp(C_d R^5).
\end{equation}
Here and below $C_d$ denotes a positive constant depending
only on $d$ and may change from line to line. Indeed, maximizing
$tR\log d-t^{5/4}$ over $t\ge0$ gives
\[
 l\log d-(l/R)^{5/4}\le C_d R^5 .
\]
Now use $F(t)\le e^{-t^{5/4}}$ and
$\sum_{l\ge0}e^{-(l/R)^{5/4}}\le 1+R\int_0^\infty e^{-t^{5/4}}\,dt$.

Choose $J\ge0$ least such that
\begin{equation}\label{eq:tail}
                     4\theta^{J+1}B_R\le 1/R ,
\end{equation}
put $m=2^J$ and take
\[
             L=\left\lceil R\log\big(2\sqrt R(m+2)(1+M_0)\big)
                   \right\rceil .
\]
By \eqref{eq:volume} we have $J\le C_d R^5$ and $L\le C_d R^6$.
In particular $(m+2)^2 L\le\exp(a_d R^5)$ for a suitable $a_d$.
Thus \eqref{eq:cutoff} holds under the assumption of the proposition.
Lemmas~\ref{lem:norm} and~\ref{lem:compare} give the norm $N$
and \eqref{eq:vnj}.

For $v\in V$ define
\[
                      f(v)_w=F(d_G(v,w)/R)\qquad(w\in V).
\]
Since $q_{\{w\}}(e_w)=1+M_0$, the term $j=0$ in \eqref{eq:norm}
gives
\[
             N(x)\ge \left(\frac{1-\theta}{1+M_0}\right)^{1/2}
                        \|x\|_\infty .
\]
When $d_G(u,v)\ge R$, the $u$-th coordinate of $f(u)-f(v)$ is
at least $1-F(1)>0$. This gives the second estimate in
\eqref{eq:scale}.

Let $\{u,v\}\in E$ and $x=f(u)-f(v)$. To estimate $P_S(x)$ for
$1\le|S|\le m$, take $a\in\C^S$ and put $U=S\cup\{u,v\}$,
$W=W_U$. The edge $\{u,v\}$ belongs to $W$. Write
\[
 D_w=F(d_W(w,u)/R)-F(d_W(w,v)/R)\qquad(w\in S).
\]
For either endpoint the distances up to $L$ are unchanged by
\eqref{eq:distance}. Above $L$ both values of $F$ are between
zero and $e^{-2L/R}$. Hence, by \eqref{eq:cutoff},
\begin{equation}\label{eq:error}
 \left|\sum_{w\in S}a_w(x_w-D_w)\right|
 \le 2\sqrt m\, e^{-2L/R}\|a\|_2\le R^{-1/2}q_S(a)^{1/2}.
\end{equation}
Apply Lemma~\ref{lem:forest} on $W$ with the vectors $a$ and
$e_u-e_v$. By Lemma~\ref{lem:compare},
\begin{align*}
 \left|\sum_{w\in S}a_wD_w\right|
 &\le (1+\eta) Q_W(a)^{1/2}Q_W(e_u-e_v)^{1/2}\\
 &\le (1+\eta)\big(2AM_1/R\big)^{1/2}q_S(a)^{1/2}.
\end{align*}
It follows from \eqref{eq:error} that
$p_j(x)\le C_0/\sqrt R$ for $0\le j\le J$, where
$C_0=1+(1+\eta)\sqrt{2AM_1}$.

Finally, there are at most $d^l$ vertices at distance $l$ from
a given vertex. Thus $\|f(v)\|_2^2\le B_R$ for every $v$, and
$\|x\|_2^2\le4B_R$. The terms with $j>J$ in \eqref{eq:norm}
have total weight $\theta^{J+1}$. By \eqref{eq:tail},
\[
                N(x)^2\le C_0^2/R+4\theta^{J+1}B_R
                         \le (C_0^2+1)/R .
\]
This proves Proposition~\ref{prop:finite}.\qed

\section{Proof of Theorem~\ref{thm:main}}

For each pair of integers $d\ge3$ and $R\ge1$, choose one graph
$G$ from each isomorphism class satisfying the hypotheses of
Proposition~\ref{prop:finite}. Denote the corresponding normed
space by $X_{d,G,R}$ and put
\[
           X_0=\ell_2\oplus_2
                \left(\bigoplus_{d,G,R}X_{d,G,R}\right)_{\ell_2}.
\]
There are only countably many summands. Squaring the component
norms and summing \eqref{eq:vnj}, we get the same inequality
on $X_0$ since $K=2A/\theta>2$.
In particular, for $\|x\|,\|y\|\le1$,
\[
                 \min\{\|x+y\|,\|x-y\|\}\le\sqrt K<2 .
\]
Thus $X_0$ is uniformly nonsquare. Every Banach space finitely
representable in $X_0$ satisfies \eqref{eq:vnj} with the same
constant, by applying it on the span of two vectors and letting
the distortion tend to one. Each such space is reflexive by
James's theorem \cite{james}. Hence $X_0$ is superreflexive.
By Enflo's theorem \cite{enflo} we may equip $X_0$ with an
equivalent uniformly convex norm. To see explicitly that one may
use a complex norm, let $p$ be a uniformly convex norm on the
underlying real space and set $p_*(x)=\max_{|z|=1}p(zx)$.
Choose $c>0$ with $p\ge c p_*$. If $p_*(x),p_*(y)\le1$ and
$p_*(x-y)\ge\varepsilon$, then $p(zx-zy)\ge c\varepsilon$ for
every $|z|=1$. Hence $p_*((x+y)/2)\le1-\delta_p(c\varepsilon)$,
where $\delta_p$ is the modulus of convexity of $p$.
Denote the resulting space by $X$.
We work in $X_0$ in the estimates below. The fixed
equivalence constants only change the two control functions and
the constant $c_d$ in \eqref{eq:gamma}.

Let $(G_n)$ have maximum degrees bounded by an integer $d\ge3$ and
$g(G_n)\to\infty$. Put
\[
 I_n=\{j\in\Z:j\ge0,\ 2^j\le\diam G_n,\
                       g(G_n)>\exp(a_d2^{5j})\}.
\]
This set is finite even when $G_n$ is a tree. For each $j\in I_n$
let $f_{n,j}$ be the map of Proposition~\ref{prop:finite} with
$R=2^j$, using an isomorphism onto the chosen representative.
Fix $v_n\in V_n$ and put
\[
       F_n(v)=\bigoplus_{j\in I_n}
                   \big(f_{n,j}(v)-f_{n,j}(v_n)\big)\in X_0 .
\]
On each edge the squared distance between the images is at most
$C^2\sum_{j\ge0}2^{-j}=2C^2$. Thus the maps are
$\sqrt2 C$-Lipschitz.

Fix $k\ge1$. There is $n_k$ such that
$g(G_n)>\exp(a_d 2^{5(k-1)})$ whenever $n\ge n_k$.
If $d_{G_n}(u,v)\ge 2^{k-1}$ and $n\ge n_k$, the first $k$
indices $0,\ldots,k-1$ belong to $I_n$. Each of the corresponding
summands separates $u,v$ by at least $b$. Hence
\[
                       \|F_n(u)-F_n(v)\|\ge b\sqrt k .
\]
Choose strictly increasing thresholds $t_k\ge 2^{k-1}$ with
$t_k>\diam G_n$ for $n<n_k$. The function taking the value zero
on $[0,t_1)$ and $b\sqrt k$ on $[t_k,t_{k+1})$ is a common lower
control tending to infinity.

On the coarse disjoint union add $n e_n$ to $F_n$ in the first
$\ell_2$ summand of $X_0$. Images of vertices in different
components $n,m$ are now at distance at least $\sqrt{n^2+m^2}$.
For each fixed $t$ there are only finitely many pairs in different
components whose original distance is at most $t$. These two
facts give the lower and upper controls across components.

To prove \eqref{eq:gamma}, increase $a_d$ so that
\[
                  2\sum_{l=0}^{R-1}d^l\le\exp(a_dR^5)
                             \qquad(R\ge1).
\]
Put $s=\min\{g(G),|V|\}$. If $s>\exp(a_dR^5)$, every ball
of radius $R-1$ has at most $|V|/2$ points. Thus at least half
of the ordered pairs have distance at least $R$. Substituting
the map from Proposition~\ref{prop:finite} into \eqref{eq:poincare}
gives
\[
             \frac{b^2}{2}\le\gamma_{X_0}(G)\frac{C^2}{R}.
\]
For $s$ sufficiently large take
$R=\lfloor(\log s/(2a_d))^{1/5}\rfloor$. Then
$R\ge\frac12(\log s/(2a_d))^{1/5}$ and $\exp(a_dR^5)\le\sqrt s<s$.
For the remaining values of $s$, test \eqref{eq:poincare} on the
indicator of a vertex of minimum degree $\delta$ times a unit
vector. Since $\delta\le 2|E|/|V|$, we get
\[
 \gamma_{X_0}(G)\ge\frac{2(|V|-1)|E|}{|V|^2\delta}
                \ge\frac{|V|-1}{|V|}\ge\frac12 .
\]
This proves \eqref{eq:gamma} after decreasing $c_d$.\qed

\section{Three consequences}

For the rest of the paper fix a sequence of connected nonbipartite
$d$-regular Ramanujan graphs $G_n$ of girth tending to infinity
with $d\ge3$ fixed. For example, take the graphs $X^{5,q}$ of
Lubotzky, Phillips and Sarnak \cite{lps} for primes $q\equiv1
\pmod{20}$, so that $5$ is a quadratic residue modulo $q$.
See \cite[Theorem~4.2.2]{dsv}. If $P_n$ denotes the normalized
adjacency matrix, then
\begin{equation}\label{eq:spectrum}
 \operatorname{spec}(P_n)\setminus\{1\}\subseteq[-r,r],
               \qquad r=\frac{2\sqrt{d-1}}d<1 .
\end{equation}

Naor asked whether some snowflake of every superreflexive space
embeds with finite average distortion into a Hilbert space.
We apply his observation relating this question to super-expansion
\cite[Question~15 and Remark~20, arXiv version]{naor}.

\begin{corollary}\label{cor:snowflake}
For every $0<\alpha\le1$, the metric space
$(X,\|x-y\|^\alpha)$ does not embed with finite average
distortion into a Hilbert space.
\end{corollary}

\begin{proof}
Take maps $F_n:V_n\to X$ with common coarse controls
$\rho_-,\rho_+$ as in Theorem~\ref{thm:main}. If the average
distortion were at most $D$, we could apply the definition
to the image of the uniform probability measure on $V_n$.
After rescaling, we would obtain maps $h_n$ into a Hilbert space,
$D$-Lipschitz for the snowflaked metric, with
\[
 \sum_{u,v\in V_n}\|h_n(F_n(u))-h_n(F_n(v))\|
 \ge\sum_{u,v\in V_n}\|F_n(u)-F_n(v)\|^\alpha .
\]
Divide by $|V_n|^2$. For every fixed $t$ the proportion of pairs
at distance at least $t$ tends to one by the degree bound. Thus
the right hand mean tends to infinity. On the other hand,
\eqref{eq:spectrum} gives \eqref{eq:poincare} with constant
$(1-r)^{-1}$ for real functions, hence also for Hilbert space
valued maps by summing over coordinates. Applying it to
$h_n\circ F_n$ and using Cauchy--Schwarz bounds the left hand mean by
$D\rho_+(1)^\alpha/\sqrt{1-r}$, a contradiction.
\end{proof}

For a scalar matrix $T=(t_{ij})$ write $|T|=(|t_{ij}|)$ and let
$T_Y$ denote the same matrix acting on $\ell_2^m(Y)$.
Following Pisier \cite[(2.2)]{pis}, put
\[
 \Delta_Y(\varepsilon)=
 \sup_{m\ge1}\ \sup\{\|T_Y\|:T\in\mathcal L(\ell_2^m),\
              \||T|\|\le1,\ \|T\|\le\varepsilon\}.
\]
Here $\|T_Y\|\le\||T|\|$ by the triangle inequality. The space
$Y$ is curved if $\Delta_Y(\varepsilon)<1$ for some
$0<\varepsilon<1$ and uniformly curved if
$\Delta_Y(\varepsilon)\to0$ as $\varepsilon\downarrow0$.
Following an observation of Lafforgue, Pisier \cite[Section~3]{pis}
showed that expanders cannot embed coarsely into a uniformly
curved space. The next assertion
answers both parts of \cite[Problem~2.4]{pis}.

\begin{corollary}\label{cor:curved}
For every equivalent norm on $X$ and every $\varepsilon>0$ we have
$\Delta_X(\varepsilon)=1$.
\end{corollary}

\begin{proof}
Let $\widetilde G_n$ be the bipartite double cover of $G_n$,
with vertices $(v,\pm1)$ and edges from $(u,s)$ to $(v,-s)$
whenever $\{u,v\}\in E_n$. It is connected since $G_n$ is
connected and contains an odd cycle. A cycle in the cover
projects to a closed walk without immediate reversals and hence
contains a cycle in its projection. Thus
$g(\widetilde G_n)\ge g(G_n)$. Moreover,
\[
 d_{\widetilde G_n}((v,1),(v,-1))\ge g(G_n)
\]
since such a path projects to an odd closed walk.

Fix an equivalent norm on $X$. By Theorem~\ref{thm:main} there
are maps $f_n:V(\widetilde G_n)\to X$ with common coarse controls
$\rho_-,\rho_+$ for this norm. Write
\[
                   h_n(v)=f_n(v,1)-f_n(v,-1).
\]
Then $\|h_n(v)\|\ge\rho_-(g(G_n))$ for every $v$. On each
edge $\{u,v\}$ of $G_n$ the two lifted edges give
\[
 \|h_n(u)+h_n(v)\|
 \le\|f_n(u,1)-f_n(v,-1)\|+\|f_n(v,1)-f_n(u,-1)\|
 \le 2\rho_+(1).
\]

Put $T_n=(I-P_n)/2$. By \eqref{eq:spectrum},
$\|T_n\|\le(1+r)/2<1$, while $|T_n|=(I+P_n)/2$ is stochastic
and symmetric. Write $S_n=(T_n)_X$ and give $V_n$ normalized
counting measure. Then $\|S_n\|\le1$ and
\[
 h_n(u)-(S_n h_n)(u)
       =\frac{1}{2d}\sum_{v\sim u}\big(h_n(u)+h_n(v)\big).
\]
It follows that $\|(I-S_n)h_n\|_2\le\rho_+(1)$ while
$\|h_n\|_2\ge\rho_-(g(G_n))\to\infty$.

Fix an integer $k\ge1$ with $((1+r)/2)^k\le\varepsilon$. Then
$\|T_n^k\|\le\varepsilon$ and $\||T_n^k|\|\le1$ since
$|T_n^k|\le |T_n|^k$ entrywise. Moreover,
\[
 \|h_n-S_n^k h_n\|_2
 \le\sum_{j=0}^{k-1}\|S_n^j(I-S_n)h_n\|_2\le k\rho_+(1).
\]
Since $S_n^k=(T_n^k)_X$, we conclude that
\[
 1\ge\Delta_X(\varepsilon)\ge\|S_n^k\|
    \ge 1-\frac{k\rho_+(1)}{\|h_n\|_2}
                \longrightarrow 1 .
 \qedhere
\]
\end{proof}

\newpage
The double covers also yield an obstruction to uniform embeddings.
Write $S_X$ and $B_X$ for the unit sphere and closed unit ball of $X$.
A uniform embedding is a uniformly continuous injection whose inverse
on its image is uniformly continuous.

\begin{corollary}\label{cor:sphere}
Neither $S_X$ nor $B_X$ embeds uniformly into any Hilbert space.
\end{corollary}

\begin{proof}
For the maps $h_n$ in the proof of Corollary~\ref{cor:curved} we have
\[
 m_n:=\min_{v\in V_n}\|h_n(v)\|\longrightarrow\infty,
 \qquad
 \max_{\{u,v\}\in E_n}\|h_n(u)+h_n(v)\|\le 2\rho_+(1).
\]
For all sufficiently large $n$ put $z_n(v)=h_n(v)/\|h_n(v)\|$.
By the reverse triangle inequality, on each edge $\{u,v\}$ we have
\[
 \|z_n(u)+z_n(v)\|
 \le \frac{\|h_n(u)+h_n(v)\|+
             \big|\|h_n(u)\|-\|h_n(v)\|\big|}{\|h_n(u)\|}
 \le \frac{4\rho_+(1)}{m_n}.
\]

Suppose that $\psi:S_X\to H$ is a uniform embedding into a Hilbert
space. The map $\Phi(x)=\psi(x)-\psi(-x)$ is odd and uniformly
continuous. Since $\|x-(-x)\|=2$ on $S_X$, uniform continuity of
$\psi^{-1}$ on $\psi(S_X)$ gives $\delta>0$ such that
$\|\Phi(x)\|\ge\delta$ for every $x\in S_X$. Put $y_n=\Phi\circ z_n$.
Then
\[
 \max_{\{u,v\}\in E_n}\|y_n(u)+y_n(v)\|
 =\max_{\{u,v\}\in E_n}\|\Phi(z_n(u))-\Phi(-z_n(v))\|
 \longrightarrow0.
\]

On the other hand, \eqref{eq:spectrum} gives $I+P_n\ge(1-r)I$.
This bound holds for $H$-valued functions by summing over an
orthonormal basis of the span of their values. With normalized
counting measure on $V_n$, expanding the squares and using
$2|E_n|=d|V_n|$ gives
\[
 \frac1{|E_n|}\sum_{\{u,v\}\in E_n}\|y_n(u)+y_n(v)\|^2
 =2\langle (I+P_n)y_n,y_n\rangle
 \ge 2(1-r)\|y_n\|_2^2
 \ge 2(1-r)\delta^2.
\]
This contradicts the preceding limit. Any uniform embedding of
$B_X$ would restrict to one of $S_X$.
\end{proof}

\section*{Acknowledgments}

The original draft was generated exclusively by GPT-Astra 6.3.
The manuscript has so far undergone almost no human revision, and
the arguments have not been subjected to systematic independent
verification.

\end{document}